\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,tabularx,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[unicode]{hyperref}
\usepackage{xurl,placeins}
\hypersetup{
  pdftitle={Polynomial boundary formulas for Legendre sums and optimal truncation sets},
  pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
  pdfkeywords={Legendre polynomials, polynomial weights, telescoping, uniqueness, interpolation}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\title[Polynomial boundary formulas for Legendre sums]{Polynomial boundary formulas for Legendre sums and optimal truncation sets}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\definecolor{externalgreen}{RGB}{0,100,60}
\hypersetup{colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=externalgreen}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\begin{abstract}
Let $P_n$ be the Legendre polynomial normalized by $P_n(1)=1$.
Over any integral domain of characteristic zero we determine when, for every
positive integer $N$, the partial sum of $W(2n+1)P_n(x)$ over $0\le n<N$
times a polynomial in $t=1-x$ is a combination of $P_{N-1}(x)$ and
$P_N(x)$ with independently chosen polynomial coefficients in $N,t$.
For nonzero $W$ depending only on its index, such a boundary exists
exactly when $W(z)=zF(z^2)$. The least factor is $t^{1+\deg F}$.
The boundary is unique and both coefficients have a forced symmetry.
For weights polynomial in both index and $t$, finite division decides
existence and gives the least factor. A version for torsion-free
coefficient rings allows zero divisors. Under triangular degree bounds
we characterize all finite sets of truncations that determine the
boundary. In odd characteristic a single block of length $p$ decides existence for every truncation and parametrizes the boundary coefficients. The construction for individual odd powers recovers the
known solution to Cui and Sun's Conjecture~2.1.
After integral rescaling at two, a single endpoint suffices modulo four
for every mixed polynomial weight.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
The Legendre polynomials are determined by $P_0(x)=1$, $P_1(x)=x$ and
\begin{equation}\label{eq:legendre}
 (n+1)P_{n+1}(x)+nP_{n-1}(x)=(2n+1)xP_n(x)\qquad(n\ge1).
\end{equation}
Write $\Z$ and $\Q$ for the integers and the rationals. For each integer $m\ge1$, Cui and Sun's Conjecture~2.1~\cite[p.~10]{CuiSun} asks for polynomials $f_i\in\Z[y]$ of degree $i$, $0\le i<m$, independent of the truncation. Set $t=1-x$ and define, for any integer $s$,
\[
 L_m(s,t)=(2s+1)^{2m}t^m+\sum_{i=0}^{m-1}f_i((2s+1)^2)t^i .
\]
The required identity for every positive integer $N$ is
\begin{equation}\label{eq:ConjA}
 t^{m+1}\sum_{n=0}^{N-1}(2n+1)^{2m+1}P_n(x)
 =N\bigl(L_m(N,t)P_{N-1}(x)-L_m(-N,t)P_N(x)\bigr).
\end{equation}
An integral difference operator gives this boundary formula at every truncation, with coefficients independent of $N$.

The adjoint identities for Delannoy polynomials of Wang and Zhong~\cite[preprint version, Thm.~2.2 and Eqs.~(2.6)--(2.7)]{WangZhong}, with $D_n(u)=P_n(2u+1)$, give the related Legendre difference operator. The public Lean development of The Omega Institute~\cite{OmegaLegendre} reports a formal proof of Cui and Sun's Conjecture~2.1 for every positive moment parameter and every positive truncation, with a single integral coefficient family for each moment. Its construction uses the same degree-lowering operator as ours, with the opposite sign. We give the precise comparison in Section~\ref{sec:T}. The additional Legendre results here characterize the admissible weights and boundary factors, prove uniqueness without degree bounds, and determine optimal numbers of truncation identities. We make no priority claim for the construction or the conjecture's proof.

Precisely, the symmetric boundary associated with a polynomial
$Q(y,t)$ is
\[
 N\bigl(Q((2N+1)^2,t)P_{N-1}(x)-Q((2N-1)^2,t)P_N(x)\bigr).
\]
The coefficients subject to triangular degree bounds are those in
$Q(y,t)=\sum_{i=0}^d f_i(y)t^i$, where $\deg f_i\le i$ and $\deg 0=-\infty$. The symbol $[y^j]f$ denotes the coefficient of $y^j$ in $f$.

\begin{theorem}[Legendre boundary formulas]\label{thm:introD}
Let $W\in\Q[z]$ and $b\in\Q[t]$ be nonzero. There is a single polynomial $Q\in\Q[y,t]$ giving the symmetric boundary form of \eqref{eq:ConjA} for the sum $b(t)\sum_{n=0}^{N-1}W(2n+1)P_n(x)$, as an identity of polynomials in $x$ for every $N\ge1$, exactly when $W(z)=zF(z^2)$ with $F\in\Q[y]$ of some degree $d$ and $t^{d+1}$ divides $b(t)$. The boundary polynomial $Q$ is then unique. For $b(t)=t^{d+1}$ its coefficients are integral if $F$ is integral. For this least factor, among candidates $\sum_{i=0}^{d} f_i(y)t^i$ with $\deg f_i\le i$, the first $d+1$ truncations determine it, or the first $d$ if $f_d=F$ is prescribed. If one chooses the truncation indices freely, the optimal numbers are $\lceil(d+1)/2\rceil$ and $\lceil d/2\rceil$, respectively.
\end{theorem}

The operator of Section~\ref{sec:T} lowers the degree of its input by one. Its iterates give the coefficients explicitly in Theorem~\ref{thm:all-weights}. For $F=y^m$ they recover the construction of~\cite{OmegaLegendre}. Existence for arbitrary odd polynomial weights then follows by linear combination, with the linear weight supplied by the classical boundary identity. Theorem~\ref{thm:all-weights} also proves the converse and uniqueness. Corollary~\ref{cor:effective} and Theorem~\ref{thm:sampling} prove the two optimality statements. In particular, the node count and the
largest truncation together decide whether any proposed sampling set is
sufficient. Corollary~\ref{cor:mixed} treats weights depending on both
the summation index and $t$.

Theorem~\ref{thm:free-endpoints} removes the symmetry hypothesis entirely.
It starts with independent polynomials $A,C$ multiplying the two endpoints.
Coprimality of consecutive Legendre polynomials forces an index shift
between $A$ and $C$. A degree reduction then rules out an even part of
an index-only weight. Corollary~\ref{cor:full-mixed-weight} gives the full
division test when the weight also depends on $t$. Corollary~\ref{cor:coeff-rings}
gives the corresponding integral statement and treats coefficient rings
with zero divisors.
Theorem~\ref{thm:one-block} classifies the unrestricted endpoints over every commutative $\mathbb F_p$-algebra for odd primes $p$, using reduction of the Legendre sequence in blocks of length $p$.

\smallskip
\begin{center}
\begin{tikzpicture}[box/.style={draw=blue!55!black,rounded corners=2pt,
minimum height=10mm,text width=4.44cm,align=center,inner sep=3pt,
font=\footnotesize},flow/.style={-{Stealth[length=1.7mm]},blue!65!black}]
\node[box,fill=blue!3] (o) at (0,0) {Difference identity\\Lemma~\ref{lem:triangular}, equation~\eqref{eq:boundary-defect}};
\node[box,fill=blue!3] (n) at (5.12,0) {Newton basis\\Lemma~\ref{lem:Newtonbasis}};
\node[box,fill=blue!3] (e) at (10.24,0) {Expansion of $P_n(1-t)$\\Remark~\ref{rem:positive-char}};
\node[box,fill=blue!6] (w) at (0,-1.47) {Odd weights\\Theorem~\ref{thm:all-weights}};
\node[box,fill=blue!6] (s) at (5.12,-1.47) {Optimal sampling\\Corollary~\ref{cor:effective}, Theorem~\ref{thm:sampling}};
\node[box,fill=blue!10] (b) at (10.24,-1.47) {Odd characteristic\\Theorem~\ref{thm:one-block}};
\node[box,fill=blue!10] (f) at (0,-2.94) {Independent endpoints\\Theorem~\ref{thm:free-endpoints}};
\node[box,fill=blue!10] (l) at (5.12,-2.94) {Boundary formulas\\Theorem~\ref{thm:introD}};
\node[box,fill=blue!10] (q) at (10.24,-2.94) {One endpoint modulo four\\Theorem~\ref{thm:four}};
\draw[flow] (o)--(n); \draw[flow] (o)--(w); \draw[flow] (w)--(f);
\draw[flow] (n)--(s); \draw[flow] (w)--(s); \draw[flow] (s)--(l);
\draw[flow] (e)--(b);
\draw[flow] (e.east)--++(.25,0)|-(q.east);
\end{tikzpicture}
\end{center}
An arrow from one box to another means that a proof in the second
uses the first. Uses that already follow from a chain of arrows are not
always drawn separately. Proposition~\ref{prop:master} writes the difference
identity in the case $F=y^m$ and is not used in the later proofs.

\section{The integral triangular operator}\label{sec:T}
For $f\in\Z[y]$, define $Tf$ by the polynomial identity
\begin{equation}\label{eq:T}
 (Tf)(z^2)=-\frac{(z+1)f((z+2)^2)+(z-1)f((z-2)^2)-2zf(z^2)}{2z}.
\end{equation}
The calculation below shows that the numerator is divisible by $2z$ over $\Z[z]$ and that the quotient is an even polynomial in $z$. By linearity this also defines $T$ on $\Q[y]$.

\begin{lemma}\label{lem:triangular}
One has $T1=0$. For integers $a\ge0$, $\binom ab$ denotes the binomial coefficient, taken to be zero if $b<0$ or $b>a$. For $d\ge1$,
\begin{equation}\label{eq:Tmatrix}
 T(y^d)=-\sum_{j=0}^{d-1}
 \left(2^{2d-2j}\binom{2d}{2j}+2^{2d-2j-1}\binom{2d}{2j+1}\right)y^j.
\end{equation}
Consequently $T$ preserves $\Z[y]$, lowers each positive degree by exactly one, and
\begin{equation}\label{eq:leadingT}
 [y^{d-1}]Tf=-8d^2[y^d]f\qquad(\deg f=d).
\end{equation}
\end{lemma}
\begin{proof}
For $g_d(z)=(z+1)(z+2)^{2d}$, the numerator in \eqref{eq:T}, before its outer minus sign, is $g_d(z)-g_d(-z)-2z^{2d+1}$. This is odd, has even integral coefficients, and has vanishing leading term. Its quotient by $2z$ is therefore an even integral polynomial. Expanding both summands of $g_d=z(z+2)^{2d}+(z+2)^{2d}$ gives
\[
 [z^{2j+1}]g_d
 = [z^{2j}](z+2)^{2d}+[z^{2j+1}](z+2)^{2d}
 =2^{2d-2j}\binom{2d}{2j}
   +2^{2d-2j-1}\binom{2d}{2j+1}
\]
for $0\le j<d$. The odd part doubles each such coefficient. Division
by $2z$ and the sign in \eqref{eq:T} give \eqref{eq:Tmatrix};
putting $f=1$ in \eqref{eq:T} gives $T1=0$. At $j=d-1$ this coefficient is
\[
 4\binom{2d}{2}+2\binom{2d}{1}=8d^2.
\]
This proves \eqref{eq:leadingT} in characteristic zero.
\end{proof}

Fix $m\ge0$ and set
\begin{equation}\label{eq:chain}
 f_m(y)=y^m,\qquad f_{i-1}=Tf_i\ (1\le i\le m),\qquad
 \widehat Q_m(z,t)=\sum_{i=0}^m f_i(z^2)t^i.
\end{equation}
At $m=0$ the recurrence for the $f_i$ is empty and $\widehat Q_0=1$.
Here $\widehat Q_m$ uses the argument $z$, while the general boundary
polynomial $Q$ uses $y=z^2$. Put $L_m(n,t)=\widehat Q_m(2n+1,t)$. Then
\begin{equation}\label{eq:chainleading}
 f_i\in\Z[y],\quad \deg f_i=i,\quad
 [y^i]f_i=(-8)^{m-i}\left(\frac{m!}{i!}\right)^2.
\end{equation}
Indeed, if $a_i=[y^i]f_i$, then $a_m=1$ and
$a_{i-1}=-8i^2a_i$ by \eqref{eq:leadingT}. Multiplying for
$i+1,\ldots,m$ yields $a_i=(-8)^{m-i}\prod_{j=i+1}^m j^2$.
In particular $f_0=(-8)^m(m!)^2$. Since $\widehat Q_m$ is even in $z$,
\begin{equation}\label{eq:reflectionL}
 L_m(-n,t)=L_m(n-1,t).
\end{equation}

To compare with~\cite{OmegaLegendre}, denote its operator by $\mathcal A$ and use $y$ for its polynomial variable. Its defining difference identity is exactly \eqref{eq:T} with the outer minus sign removed, so $\mathcal A=-T$. Its coefficient of $t^i$ is therefore
\[
 (-1)^{m-i}\mathcal A^{m-i}(y^m)=T^{m-i}(y^m)=f_i(y).
\]
Thus its finite inverse construction gives exactly $\widehat Q_m(z,t)$ after evaluation at $y=z^2$, including the same integrality and exact degrees. Formula~\eqref{eq:chainleading} follows from the same leading-coefficient calculation. These are common parts of the two treatments. Section~\ref{sec:Legendre} addresses the converse, uniqueness and optimal truncations.

\begin{proposition}[Master difference identity]\label{prop:master}
For every $m\ge0$,
\begin{align}
 &(z+1)\widehat Q_m(z+2,t)+(z-1)\widehat Q_m(z-2,t)-2z(1-t)\widehat Q_m(z,t)
   =2z^{2m+1}t^{m+1},\label{eq:masterz}\\
 &(n+1)L_m(n+1,t)+nL_m(n-1,t)-(2n+1)(1-t)L_m(n,t)
   =(2n+1)^{2m+1}t^{m+1}.\label{eq:mastern}
\end{align}
\end{proposition}
\begin{proof}
For $i\ge1$, \eqref{eq:T} gives
\[
 (z+1)f_i((z+2)^2)+(z-1)f_i((z-2)^2)-2zf_i(z^2)=-2zf_{i-1}(z^2).
\]
For $i=0$ the left side is zero. Summing after multiplication by $t^i$ gives
$-2z\sum_{i=1}^m f_{i-1}(z^2)t^i$. The additional term $2zt\widehat Q_m$ cancels this sum except for $2zf_m(z^2)t^{m+1}$. This is \eqref{eq:masterz}. Substitute $z=2n+1$ and divide by $2$ to obtain \eqref{eq:mastern}.
\end{proof}

\begin{lemma}[Action on the Newton basis]\label{lem:Newtonbasis}
For $k\ge0$ put $\nu_k(y)=\prod_{r=1}^k(y-(2r-1)^2)$, with empty product $\nu_0=1$. Then
\begin{equation}\label{eq:Tb}
 T\nu_k=-8k^2\nu_{k-1}\quad(k\ge1).
\end{equation}
\end{lemma}
\begin{proof}
The degree and leading coefficient follow from Lemma~\ref{lem:triangular}. For $z=2j-1$, $1\le j<k$, the three numbers $(z-2)^2,z^2,(z+2)^2$ are roots of $\nu_k$, including $(z-2)^2=1$ when $j=1$. Formula~\eqref{eq:T} therefore gives each of the $k-1$ distinct roots of $\nu_{k-1}$.
\end{proof}

\section{Odd Legendre weights and determining truncations}\label{sec:Legendre}
For $Q\in\Q[y,t]$, define $L_Q(n,t)=Q((2n+1)^2,t)$. At $t=1-x$, write
\[
 B_N(Q)=N\bigl(L_Q(N,t)P_{N-1}(x)-L_Q(N-1,t)P_N(x)\bigr),\qquad B_0(Q)=0.
\]
Since $L_Q(-N,t)=L_Q(N-1,t)$, this includes the form in \eqref{eq:ConjA}. Let $T$ act on the coefficients in $y$ of a polynomial in $t$. The Legendre recurrence yields
\begin{equation}\label{eq:boundary-defect}
 B_{n+1}(Q)-B_n(Q)=(2n+1)\,((t-T)Q)((2n+1)^2,t)P_n(x)\qquad(n\ge0).
\end{equation}
For $n\ge1$ put $z=2n+1$ and abbreviate $L_j=L_Q(j,t)$.
Expansion of the two boundaries gives
\begin{align*}
 B_{n+1}(Q)-B_n(Q)
 &=\bigl((n+1)L_{n+1}+nL_{n-1}\bigr)P_n
   - L_n\bigl((n+1)P_{n+1}+nP_{n-1}\bigr)\\
 &=\bigl((n+1)L_{n+1}+nL_{n-1}-z(1-t)L_n\bigr)P_n .
\end{align*}
Here the recurrence was applied at $x=1-t$. Since
$n+1=(z+1)/2$ and $n=(z-1)/2$, the coefficient of $P_n$ is
\[
 \tfrac12\bigl((z+1)L_{n+1}+(z-1)L_{n-1}-2zL_n\bigr)+ztL_n
 =-z(TQ)(z^2,t)+ztQ(z^2,t).
\]
At $n=0$ the displayed defect is
$B_1(Q)=L_Q(1,t)-(1-t)L_Q(0,t)$, as $P_0=1$ and $P_1=1-t$.
Formula~\eqref{eq:T} at $z=1$ gives this same expression.

\begin{theorem}[Polynomial weights and their boundary factors]\label{thm:all-weights}\label{thm:Legendre}
Let $W(z),b(t)$ be nonzero rational polynomials. There is a polynomial $Q(y,t)$ such that
\begin{equation}\label{eq:W-all}
 b(t)\sum_{n=0}^{N-1}W(2n+1)P_n(x)=B_N(Q)\qquad(N\ge1)
\end{equation}
if and only if $W(z)=zF(z^2)$ for some $F\in\Q[y]$ of degree $d$ and $t^{d+1}\mid b(t)$. In that case $Q$ is unique and is given by
\begin{equation}\label{eq:W-formula}
 Q(y,t)=\frac{b(t)}{t^{d+1}}\,Q_F(y,t),\qquad
 Q_F(y,t)=\sum_{i=0}^{d}t^i T^{d-i}F(y).
\end{equation}
In particular, $F(y)=y^m$ recovers the integral, truncation-independent coefficients in \eqref{eq:chain} and the identity \eqref{eq:ConjA}.
\end{theorem}
\begin{proof}
Suppose \eqref{eq:W-all} holds. Differences at consecutive $N$ and \eqref{eq:boundary-defect} give, after cancellation of the nonzero polynomial $P_n(1-t)$ in $\Q[t]$,
\[
 b(t)W(2n+1)=(2n+1)((t-T)Q)((2n+1)^2,t).
\]
The coefficient of each power of $t$ in
$b(t)W(z)-z((t-T)Q)(z^2,t)$ is a polynomial in $z$ with
infinitely many distinct roots $1,3,5,\ldots$; hence every
coefficient vanishes. Evaluating this polynomial identity at $z$ and
$-z$ gives $b(t)(W(z)+W(-z))=0$. Since $b\ne0$ and $\Q[z,t]$
has no zero divisors, $W$ is odd. Collecting its odd powers gives
$W(z)=zF(z^2)$ for a unique $F$. Cancel $z$ and compare the
coefficients of $z^{2j}$ to obtain
\[
                         (t-T)Q=b(t)F \quad\text{in }\Q[y,t].
\]

For $H(y,t)=\sum_{i=0}^s h_i(y)t^i$ define
$E(H)=\sum_{i=0}^s T^i h_i$, with $T^0$ the identity. Then
\[
 E(tH)=\sum_{i=0}^s T^{i+1}h_i=E(TH),\qquad
 E((t-T)H)=0 .
\]
Writing $b(t)=\sum_{i\ge0}\beta_i t^i$ with finitely many nonzero
coefficients, we obtain $0=E(bF)=\sum_i\beta_iT^iF$.
By \eqref{eq:leadingT}, $F,TF,\ldots,T^dF$ have degrees
$d,d-1,\ldots,0$ and nonzero leading coefficients; $T^{d+1}F=0$.
If one of $\beta_0,\ldots,\beta_d$ were nonzero, the smallest such
index would contribute the only term of highest degree. Thus each
of these $d+1$ coefficients is zero, or $t^{d+1}\mid b(t)$.

For the converse multiply out
\begin{align*}
 (t-T)Q_F
 &=\sum_{i=0}^d t^{i+1}T^{d-i}F-
   \sum_{i=0}^d t^iT^{d+1-i}F
 =t^{d+1}F-T^{d+1}F=t^{d+1}F .
\end{align*}
Since $T$ acts on $y$ alone, $Q=(b/t^{d+1})Q_F$ solves
$(t-T)Q=bF$. Summing \eqref{eq:boundary-defect} over $0\le n<N$
and using $B_0=0$ gives \eqref{eq:W-all}. If $H\ne0$ and
$h_s\ne0$ is the coefficient of its highest power $t^s$, then
$[t^{s+1}](t-T)H=h_s\ne0$. Hence $t-T$ is injective and $Q$
is unique. Integrality for $F\in\Z[y]$ and $b=t^{d+1}$ follows
by iterating \eqref{eq:Tmatrix}.
\end{proof}

\begin{corollary}[Weights depending on the evaluation point]\label{cor:mixed}
Fix the symmetric boundary $B_N$ defined above. Let $G(z,t)\in\Q[z,t]$
be nonzero. There exists a nonzero
$b(t)\in\Q[t]$ and $Q\in\Q[y,t]$ with
\[
 b(t)\sum_{n=0}^{N-1}G(2n+1,t)P_n(1-t)=B_N(Q)\qquad(N\ge1)
\]
if and only if $G(z,t)=zH(z^2,t)$ for some $H\in\Q[y,t]$.
For such a weight write $H=\sum_i h_i(y)t^i$ and
$R(y)=\sum_iT^ih_i(y)$. If $R=0$, every $b$ works. If $R\ne0$,
the admissible factors are precisely the multiples of
$t^{1+\deg R}$. In both cases $Q$ is unique for a given $b$.
\end{corollary}
\begin{proof}
The same differences and coefficient comparison as above force
$bG=z((t-T)Q)(z^2,t)$, so $G$ must be odd in $z$ and $(t-T)Q=bH$.
For $i\ge1$ the terms of
\[
 (t-T)\sum_{j=0}^{i-1}t^{i-1-j}T^j h_i=t^ih_i-T^ih_i
\]
cancel in consecutive pairs. Summing over $i$ gives
\[
 H=(t-T)U+R,\qquad
 U=\sum_{i\ge1}\sum_{j=0}^{i-1}t^{i-1-j}T^j h_i .
\]
Subtracting $b(t-T)U$ from the desired equation gives
$(t-T)(Q-bU)=bR$. If $R=0$, take $Q=bU$. If
$R\ne0$, Theorem~\ref{thm:all-weights} gives the divisibility
criterion and $Q=bU+(b/t^{1+\deg R})Q_R$. In either case the
injectivity already proved gives uniqueness. Each solution gives
the required boundary by summation of \eqref{eq:boundary-defect}.
\end{proof}

For example, $G(z,t)=z(tz^2+8)$ gives $H=ty+8$, hence
$R=Ty+8=-8+8=0$. Thus $b=1$ works and $Q=y$. More generally,
the classification above and the sampling results below hold over
any field of characteristic zero. The odd integer nodes remain
distinct, and the coefficients used in the recurrence and in
\eqref{eq:leadingT} remain nonzero in its prime subfield.

\begin{corollary}[Uniform canonicity]\label{cor:unique}
For $F=y^m$ in \eqref{eq:W-formula}, a family $(g_i)_{0\le i\le m}$ in $\Q[y]$ that gives \eqref{eq:ConjA} for every $N$ equals the canonical family in \eqref{eq:chain}, even without degree bounds.
\end{corollary}
\begin{proof}
Take $b=t^{m+1}$ and $Q=\sum_i g_i(y)t^i$ in Theorem~\ref{thm:all-weights}.
\end{proof}

\begin{corollary}[Optimal initial blocks]\label{cor:effective}
Let $F$ have degree $d\ge0$, $b=t^{d+1}$, and suppose $Q=\sum_{i=0}^{d}g_i(y)t^i$ with $\deg g_i\le i$. The first $d+1$ truncations of \eqref{eq:W-all} force $Q=Q_F$. If $g_d=F$ is prescribed, the first $d$ suffice. Both initial blocks have minimum length.
\end{corollary}
\begin{proof}
Put $g_{-1}=g_{d+1}=0$, and let $\mathbf 1_{\{i=d+1\}}$
be $1$ if $i=d+1$ and $0$ otherwise. For $0\le i\le d+1$ the coefficient of $t^i$ in $(t-T)Q-t^{d+1}F$ is
\[
 H_i=g_{i-1}-Tg_i-\mathbf 1_{\{i=d+1\}}F.
\]
Let $R_N$ be the right side of \eqref{eq:W-all} minus the left side,
with $R_0=0$. Then \eqref{eq:boundary-defect} yields
\[
 R_{n+1}-R_n=(2n+1)P_n(1-t)
     \sum_{i=0}^{d+1}H_i((2n+1)^2)t^i .
\]
The prefactor is a nonzero polynomial. Thus $R_1=\cdots=R_L=0$
is equivalent, by successive subtraction and summation, to
$H_i((2n+1)^2)=0$ for every $i$ and $0\le n<L$. Now $H_0=-Tg_0=0$
because $g_0$ is constant. For $1\le i\le d$, the two terms
$g_{i-1}$ and $Tg_i$ have degree at most $i-1$, and
$H_{d+1}=g_d-F$ has degree at most $d$. The $L$ nodes are pairwise
distinct, so $L=d+1$ forces every $H_i$ to vanish. If $g_d=F$,
then $H_{d+1}=0$ beforehand and $L=d$ suffices. In either case
$(t-T)Q=t^{d+1}F$, which uniquely determines $Q$.

For sharpness choose $c\in\Q\setminus\{0\}$. In the unrestricted case put $g_d=F+c\nu_d$ and $g_{i-1}=Tg_i$ for $1\le i\le d$. The sole possibly nonzero defect is $H_{d+1}=c\nu_d$, which vanishes at the first $d$ nodes. In the normalized case $d\ge1$, put $g_d=F$, $g_{d-1}=TF+c\nu_{d-1}$, and continue the same recursion from $i=d-1$ down. Here $H_d=c\nu_{d-1}$ vanishes at the first $d-1$ nodes. For $d=0$ prescribing $g_0=F$ determines $Q$ with no tests.
\end{proof}

\begin{theorem}[Freely chosen truncations]\label{thm:sampling}
In Corollary~\ref{cor:effective} put $D=d$ when the top coefficient
is free and $D=d-1$ when it is prescribed. For $D=-1$ the boundary
is already determined. Suppose $D\ge0$. For any finite set $S$ of
positive integers put $u_j=(2j+1)^2$ for $j\ge0$ and
$\mathcal N(S)=\{u_{N-1},u_N:N\in S\}$. The truncations in $S$
determine $Q$ if and only if both conditions hold:
\begin{equation}\label{eq:sampling}
 |\mathcal N(S)|\ge D+1
 \quad\text{and}\quad \text{there exists }N\in S\text{ with }N>D .
\end{equation}
The minimum cardinality is $\lceil(D+1)/2\rceil$, attained by
pairwise nonconsecutive indices greater than $D$.
\end{theorem}
\begin{proof}
The difference between a candidate and the prescribed boundary is
$H(y,t)=\sum_{i=0}^D h_i(y)t^i$ with $\deg h_i\le i$.
Set $p_j(t)=P_j(1-t)$. For $N\ge1$ the vanishing of $B_N(H)$ is
equivalent to
\begin{equation}\label{eq:sample-edge}
 H(u_N,t)p_{N-1}(t)=H(u_{N-1},t)p_N(t) .
\end{equation}
The recurrence gives $\deg P_j=j$ by induction since $xP_j(x)$
has degree $j+1$ and the term with index $j-1$ cannot cancel its
leading coefficient. Substitution of $x=1-t$ gives $\deg p_j=j$.
At $t=0$, $p_0(0)=p_1(0)=1$ and
$(j+1)p_{j+1}(0)=(2j+1)-j=j+1$ proves $p_j(0)=1$ inductively.
Consecutive $p_j$ are coprime: any common irreducible divisor of
$p_N,p_{N-1}$ divides $(N-1)p_{N-2}$ by the recurrence if $N\ge2$,
and induction would make it divide $p_0=1$.

First suppose $|\mathcal N(S)|\le D$. Then
\[
 H(y,t)=t^D\prod_{u\in\mathcal N(S)}(y-u)
\]
is nonzero, satisfies the degree bounds and obeys
\eqref{eq:sample-edge} on $S$. Next suppose all $N\in S$ satisfy
$N\le D$. The polynomial
$H=\sum_{i=0}^D t^iT^{D-i}\nu_D$ has highest coefficient $\nu_D\ne0$
and satisfies $(t-T)H=t^{D+1}\nu_D$. More explicitly, iterating
\eqref{eq:Tb} gives $T^{D-i}\nu_D=(-8)^{D-i}(D!/i!)^2\nu_i$ for
$0\le i\le D$, so every coefficient meets the degree bound. The polynomial $\nu_D$ vanishes
at $u_0,\ldots,u_{D-1}$; summing \eqref{eq:boundary-defect} gives
$B_N(H)=0$ for every $1\le N\le D$. These two constructions prove
necessity, including $D=0$ with $S$ empty.

For sufficiency assume \eqref{eq:sampling} and let a nonzero $H$
satisfy \eqref{eq:sample-edge} throughout $S$. Choose the least
$e$ for which $h_e\ne0$, so that $t^e$ divides $H$. At any given
edge, identity~\eqref{eq:sample-edge} implies that the two evaluations
of $H$ either both vanish or are both nonzero. If every sampled edge
has zero evaluations, $h_e$ vanishes at $D+1$ distinct nodes despite
$\deg h_e\le e\le D$. Thus there is a largest index $M\in S$ whose
two evaluations are nonzero. At this edge coprimality implies that
$p_M$ divides $H(u_M,t)$. Since $p_M(0)=1$, it is coprime to
$t^e$. Consequently $t^e p_M$ divides the nonzero polynomial
$H(u_M,t)$ of degree at most $D$, giving
\begin{equation}\label{eq:Mbound}
 M+e\le D .
\end{equation}

Every sampled edge above $M$ has zero evaluations. Such an edge
cannot have index $M+1$, because that would force $H(u_M,t)=0$.
Let $\mathcal J$ be the set of distinct nodes from these higher
edges, and put $k=|\mathcal J|$. Condition~\eqref{eq:sampling} and
\eqref{eq:Mbound} guarantee at least one such edge, so $k>0$.
All $v\in\mathcal J$ satisfy $v>u_M$. Each is a root of $h_e$,
which gives $k\le e$. The remaining sampled nodes lie in
$\{u_0,\ldots,u_M\}$. Hence
\[
 D+1\le |\mathcal N(S)|\le k+M+1\le e+M+1\le D+1.
\]
Equality forces $e=k$. Thus $h_e(y)=c\prod_{v\in\mathcal J}(y-v)$
for a nonzero constant $c$. Taking the coefficient of $t^e$ in
\eqref{eq:sample-edge} at $N=M$ gives $h_e(u_M)=h_e(u_{M-1})$,
because $p_M(0)=p_{M-1}(0)=1$. But all the rational numbers
$v-u_{M-1}>v-u_M>0$ for $v\in\mathcal J$, so their two products
are distinct in $\Q$. Their difference stays nonzero under the prime-field
embedding into any characteristic-zero field, and multiplication by
$c(-1)^k\ne0$ preserves inequality of the two values. This contradicts
$h_e(u_M)=h_e(u_{M-1})$ and proves sufficiency.

Finally, $s$ indices supply at most $2s$ distinct nodes. Thus
$2s\ge D+1$ is necessary. For $s=\lceil(D+1)/2\rceil$, take
$D+1,D+3,\ldots,D+2s-1$; these indices supply $2s$ distinct
nodes and satisfy the second condition of \eqref{eq:sampling}.
\end{proof}

For example, take $d=4$ with the top coefficient free. The
three indices $5,7,9$ probe the six nodes
$9^2,11^2,13^2,15^2,17^2,19^2$ and determine the five coefficient
polynomials. Three successive indices $5,6,7$ probe only four nodes.
In that case the perturbation
\[
 t^4(y-9^2)(y-11^2)(y-13^2)(y-15^2)
\]
preserves all three observations. Thus the placement of a minimal
number of samples matters. With the top coefficient prescribed,
the indices $4,6$ already suffice, by the same criterion with $D=3$.
For a mixed example with $D=4$, the indices $1,2,6$ supply the
five nodes $1,9,25,121,169$. Theorem~\ref{thm:sampling} therefore
determines the boundary even though only one index exceeds $4$.
In contrast, $1,2,3,4$ supply five nodes but fail the second
condition: the perturbation with highest coefficient $\nu_4$
constructed in the proof vanishes on that entire initial block.

For the evaluation at $x=1$, write the right side of
\eqref{eq:ConjA} as $B_N(Q_{y^m})=(1-x)^{m+1}S(x)$, where
$S(x)=\sum_{n=0}^{N-1}(2n+1)^{2m+1}P_n(x)$. The product rule
gives $B_N(Q_{y^m})^{(m+1)}(1)=(-1)^{m+1}(m+1)!\,S(1)$, since all
derivatives of $(1-x)^{m+1}$ of order at most $m$ vanish at $1$. Since \eqref{eq:legendre} gives $P_n(1)=1$, the value of the original sum is
$(-1)^{m+1}B_N(Q_{y^m})^{(m+1)}(1)/(m+1)!$, with differentiation in $x$.
For $m=1,2$, \eqref{eq:Tmatrix} gives $Ty=-8$ and $T(y^2)=-32y-48$,
so that $T^2(y^2)=(-32)(-8)=256$. The resulting boundary polynomials are $Q_y=ty-8$ and $Q_{y^2}=t^2y^2+t(-32y-48)+256$. The next two chains agree with Cui and Sun~\cite[Theorems~2.4--2.5]{CuiSun}. They are
\begin{align*}
 m=3:\quad &f_2=-72y^2-400y-256,\quad f_1=2304y+6656,\quad f_0=-18432,\\
 m=4:\quad &f_3=-128y^3-1568y^2-3584y-1280,\quad
 f_2=9216y^2+101376y+136704,\\
 &f_1=-294912y-1253376,\quad f_0=2359296 .
\end{align*}

\section{Unrestricted polynomial boundary coefficients}\label{sec:free-boundaries}

The converse admits a formulation in which the two boundary coefficients
are independent polynomials in the truncation index and the variable $t$.
We continue to write $t=1-x$.

\begin{theorem}[Unrestricted polynomial coefficients at two consecutive endpoints]
\label{thm:free-endpoints}
Let $K$ be a field of characteristic zero, let $W\in K[z]$ and
$b\in K[t]$ be nonzero, and let $A,C\in K[s,t]$. Suppose that, in $K[t]$
for every positive integer $N$,
\begin{equation}\label{eq:free-bound}
 b(t)\sum_{n=0}^{N-1} W(2n+1)P_n(1-t)
   =A(N,t)P_{N-1}(1-t)-C(N,t)P_N(1-t).
\end{equation}
Then $W(z)=zF(z^2)$ for a polynomial $F\in K[y]$, and $t^{d+1}$
divides $b(t)$, where $d=\deg F$. Put
\[
 Q(y,t)=\frac{b(t)}{t^{d+1}}\sum_{i=0}^d t^iT^{d-i}F(y).
\]
Both coefficients in \eqref{eq:free-bound} are uniquely determined:
\[
 A(s,t)=sQ((2s+1)^2,t),\qquad C(s,t)=sQ((2s-1)^2,t).
\]
Conversely, these polynomials give \eqref{eq:free-bound} for every $N$.
\end{theorem}

\begin{proof}
\emph{Eliminating one boundary coefficient.}
In this proof write $p_n=P_n(1-t)$. Consecutive $p_n,p_{n-1}$ are coprime:
if they had a common root in an algebraic closure of $K$, the recurrence
would force successively $p_{n-2},\ldots,p_0$ to vanish there, whereas
$p_0=1$. The same recurrence gives $\deg_t p_n=n$, since the highest
term of $(2n+1)(1-t)p_n$ cannot be canceled by $n p_{n-1}$.
Subtract \eqref{eq:free-bound} at $n$ from its value at $n+1$ and use
$(n+1)p_{n+1}=(2n+1)(1-t)p_n-np_{n-1}$. Moving all terms to the left gives,
for integers $n\ge1$,
\[
 \begin{split}
 0={}&\left[A(n+1,t)+C(n,t)-\frac{(2n+1)(1-t)}{n+1}C(n+1,t)
                    -b(t)W(2n+1)\right]p_n\\
    &+\left[\frac{n}{n+1}C(n+1,t)-A(n,t)\right]p_{n-1}.
 \end{split}
\]
Hence $p_n$ divides $nC(n+1,t)-(n+1)A(n,t)$ in $K[t]$. Its dividend
has $t$-degree bounded independently of $n$, so for all sufficiently large
integers $n$ the dividend is zero. Each coefficient in $t$ of the dividend
is polynomial in $n$, and $K$ has characteristic zero. We obtain the
identity $sC(s+1,t)=(s+1)A(s,t)$ in $K[s,t]$. At $s=0$ it gives
$A(0,t)=0$. Write $A(s,t)=sU(2s+1,t)$, which defines $U\in K[z,t]$
uniquely since $2$ is invertible. Cancellation in the identity then gives
$C(s,t)=sU(2s-1,t)$.

\emph{Eliminating the even part of the weight.}
Substituting these two expressions in the coefficient of $p_n$ above,
multiplying by $2$, and setting $z=2n+1$ yields the polynomial identity
\[
 \mathcal L_t U=2b(t)W(z),\quad
 (\mathcal L_t U)(z)=(z+1)U(z+2,t)+(z-1)U(z-2,t)-2z(1-t)U(z,t).
\]
Indeed it holds for infinitely many $z$. This operator reverses parity
in $z$. Over $K(t)$ it is injective, as its action on a nonzero polynomial
of degree $h$ produces a term of degree $h+1$ with leading coefficient
$2t$ times the original leading coefficient.

Here is the obstruction to an even part of $W$. For odd $h\ge1$ the
binomial expansion gives
\[
 \mathcal L_t(z^h)=2t z^{h+1}+4h^2z^{h-1}
               +\sum_{i=0}^{(h-3)/2} c_{h,i}z^{2i},
 \qquad c_{h,i}\in K.
\]
The sum is empty when $h=1$. The coefficient of $z^{h-1}$ equals
$8\binom h2+4\binom h1=4h^2$.
In the quotient of the space of even polynomials in $K(t)[z]$ by
$\mathcal L_t$ of the odd polynomials, each class has a unique constant
representative. Existence follows by subtracting multiples of
$\mathcal L_t(z^{2j-1})$ successively to remove the terms of degrees
$2j\ge2$. Uniqueness follows because the image of a nonzero odd
polynomial has degree at least two. Denote the constant representative
of $z^{2j}$ by $r_j(t)$. We have $r_0=1$ and, for $j\ge1$,
\[
 r_j(t)=-\frac{2(2j-1)^2}{t}r_{j-1}(t)
 -\frac{1}{2t}\sum_{i=0}^{j-2}c_{2j-1,i}r_i(t).
\]
Induction gives a pole of order exactly $j$ at $t=0$ for $r_j$ when
$j\ge1$. The first summand has order $j$, with nonzero leading
coefficient in characteristic zero, whereas each term of the second
sum has order at most $j-1$. In fact the coefficient of $t^{-j}$
is $(-2)^j\prod_{a=1}^j(2a-1)^2$, obtained by multiplying the
first coefficient in the displayed recurrence down to $r_0=1$.
In a finite linear relation with highest nonzero coefficient indexed
by $j$, multiplication by $t^j$ and evaluation at $0$ therefore leaves
only that coefficient times this nonzero product. Thus
$r_0,r_1,\ldots$ are linearly independent over $K$. If the even part of $W$ were a nonzero
$\sum_{j=0}^m w_jz^{2j}$, with $w_j\in K$, division by the nonzero
scalar $2b(t)$ in $K(t)$ would put it in the image of $\mathcal L_t$
on odd polynomials. Its constant representative $\sum_j w_jr_j(t)$
would then have to vanish, contradicting independence.

\emph{Recovering the symmetric formula.}
We have proved $W=zF(z^2)$. The odd part of $U$ has image equal to the
even part of $2bW$, which vanishes. Injectivity forces $U$ to be even,
so $U(z,t)=Q(z^2,t)$. By \eqref{eq:T}, division of the identity
$\mathcal L_t U=2bW$ by $2z$ gives $(t-T)Q=b(t)F$.
The argument of Theorem~\ref{thm:all-weights} applies over $K$:
the polynomials $F,TF,\ldots,T^dF$ have distinct degrees because their
successive leading multipliers $-8j^2$ are nonzero in $K$. The theorem
therefore gives the stated divisibility, the displayed unique $Q$, and
the converse by summing \eqref{eq:boundary-defect}.
\end{proof}

\begin{corollary}[Index and spectral variable in the same weight]
\label{cor:full-mixed-weight}
Let $K$ be a field of characteristic zero and $G\in K[z,t]$ be nonzero. In \eqref{eq:free-bound}, replace
$W(2n+1)$ by $G(2n+1,t)$. The following finite calculation decides
existence and gives the least factor in $K[t]$ under divisibility.
Start with $H=2G$ and $V=0$. While $H$ has positive degree $j$ in $z$,
let $a(t)=[z^j]H$ and make the two replacements
\[
 V\longleftarrow V+\frac{a(t)}{2t}z^{j-1},\qquad
 H\longleftarrow H-\mathcal L_t\left(\frac{a(t)}{2t}z^{j-1}\right).
\]
Write $r(t)$ for the final $H$, allowing zero. A factor exists precisely
when $r(t)=0$. In that case define
\[
 k=\max\bigl(\{0\}\cup
 \{-\operatorname{ord}_{t=0}v(t):v(t)\ne0
                          \text{ is a coefficient of }V\text{ in }z\}\bigr).
\]
Here the order at zero is the smallest exponent of $t$ with nonzero
coefficient in the Laurent polynomial $v$. The admissible factors are
exactly the nonzero multiples of $t^k$. For any such $b$ the unique
pair is $A(s,t)=s\,b(t)V(2s+1,t)$ and
$C(s,t)=s\,b(t)V(2s-1,t)$.
\end{corollary}
\begin{proof}
The leading coefficient calculation in Theorem~\ref{thm:free-endpoints}
shows that each step cancels the highest degree of $H$. The only
division is by $2t$, so at termination $2G=\mathcal L_t V+r$ with
$V\in K[t,t^{-1}][z]$ and $r\in K[t,t^{-1}]$. This decomposition
is unique over $K(t)$: the image of a nonzero polynomial of $z$-degree
$j$ has degree $j+1$, and hence cannot be constant. The consecutive
endpoint calculation in the same theorem requires
$2bG=\mathcal L_t U$ for a polynomial $U\in K[z,t]$. Uniqueness of the
decomposition gives $br=0$ and $U=bV$. Thus $r$ must vanish.
When it does, $bV$ is polynomial exactly when $b$ clears the greatest
pole order $k$. To verify the converse explicitly, write $p_n=P_n(1-t)$,
$U=bV$ and $U_j=U(2j+1,t)$. For $n\ge1$ let
$E_n=n(U_n p_{n-1}-U_{n-1}p_n)$ and put $E_0=0$. Subtraction gives
\[
 E_{n+1}-E_n
 =\big((n+1)U_{n+1}+nU_{n-1}-(2n+1)(1-t)U_n\big)p_n
 =\tfrac12(\mathcal L_t U)(2n+1,t)p_n .
\]
Here $(n+1)p_{n+1}+np_{n-1}=(2n+1)(1-t)p_n$.
At $n=0$ the same expression reduces to $U_1-(1-t)U_0=E_1$.
Since $\mathcal L_t U=2bG$, summing these increments for
$0\le n<N$ yields the claimed endpoints.
\end{proof}

For example take $G(z,t)=tz^2+2$. The identity
$\mathcal L_t(z)=2tz^2+4$ gives $r=0$, $V=z$ and $k=0$. The boundary
is $N((2N+1)P_{N-1}(1-t)-(2N-1)P_N(1-t))$.
This example exhibits how dependence on $t$ permits an even index weight.

\begin{corollary}[Integral coefficients and zero divisors]\label{cor:coeff-rings}
Let $R$ be a nonzero commutative ring with identity, torsion-free as an
abelian group. This means that $ma=0$ with $m$ a nonzero integer and
$a\in R$ implies $a=0$. Write $R_{\Q}=R\otimes_{\Z}\Q$. Take
$G\in R[z,t]$ and a prescribed factor $b\in R[t]$. Require the
two endpoint coefficients to belong to $R[s,t]$ and the identity
\eqref{eq:free-bound}, with $W$ replaced by $G$, to hold in
$R_{\Q}[t]$ for every $N\ge1$.

Define $\mathcal D_t=\mathcal L_t/2$. Divide $G$ in descending
powers of $z$, obtaining
\[
 G=\mathcal D_t V+\rho,\qquad
 V\in R[t,t^{-1}][z],\qquad \rho\in R[t,t^{-1}].
\]
The endpoint coefficients exist exactly when
\[
 b\rho=0\qquad\text{and}\qquad bV\in R[t,z].
\]
In that case the unique coefficients are
$s(bV)(2s+1,t)$ and $s(bV)(2s-1,t)$. They are of the symmetric
form of Theorem~\ref{thm:all-weights} exactly when $bV$ contains
only even powers of $z$.
If $R$ is a domain of characteristic zero and $G=W$ depends only
on $z$, the classification and least factor of
Theorem~\ref{thm:free-endpoints} hold over $R$. For a mixed weight
over that domain the least factor when it exists is the power of $t$
in Corollary~\ref{cor:full-mixed-weight}. The sampling criterion of
Theorem~\ref{thm:sampling} holds over every $R$ in the present statement.
\end{corollary}
\begin{proof}
For any $h\ge0$ expand the two shifts of $z^h$. In their sum the
terms multiplied by $z$ retain the even shifts and the terms coming
from $+1$ and $-1$ retain the odd shifts. Subtracting
$z^{h+1}(1-t)$ gives
\[
 \mathcal D_t z^h=t z^{h+1}
 +\sum_{\substack{2\le j\le h\\j\ \mathrm{even}}}
         2^j\binom hj z^{h-j+1}
 +\sum_{\substack{1\le j\le h\\j\ \mathrm{odd}}}
         2^j\binom hj z^{h-j}.
\]
Thus the coefficients are integral without inverting $2$ in $R$.
Starting from residual $G$ and quotient zero, remove a leading term
$a(t)z^j$, $j\ge1$, by subtracting
$\mathcal D_t(a(t)t^{-1}z^{j-1})$ and adding $a(t)t^{-1}z^{j-1}$
to the quotient. The degree falls at each step. Multiplication by $t$
is a unit operation in the Laurent ring, so a nonzero quotient of
degree $h$ has image of degree $h+1$, even if its leading coefficient
is a zero divisor. Consequently the quotient and scalar residual are unique.

The map $R\to R_{\Q}$ is injective: its kernel consists of elements
annihilated by a nonzero integer. Suppose that $A,C$ give the
asserted identity. Choose a basis for the finite-dimensional
$\Q$-vector subspace of $R_{\Q}$ spanned by the coefficients of
$A,C,bG$. Taking coordinates in this basis gives one rational
endpoint identity per coordinate, because every $P_n$ has rational
coefficients. The elimination in Theorem~\ref{thm:free-endpoints}
gives a polynomial $U$ in $z,t$ in each coordinate, with
$\mathcal D_t U$ equal to the corresponding coordinate of $bG$.
For a zero coordinate of the weight the same elimination gives
$\mathcal D_t U=0$, so the leading-degree calculation gives $U=0$.
Collecting the coordinates produces $U\in R_{\Q}[z,t]$ with
$\mathcal D_t U=bG$, $A=sU(2s+1,t)$ and $C=sU(2s-1,t)$.
The other division of $bG$ is $\mathcal D_t(bV)+b\rho$.
Uniqueness over $R_{\Q}[t,t^{-1}]$ forces $b\rho=0$ and $U=bV$.
All Laurent coefficients of $bV$ already belong to $R$. Injectivity
of $R\to R_{\Q}$ implies that each negative-power coefficient is
zero in $R$. Conversely the two stated conditions give the polynomial
$U=bV$ over $R$. Substitution in the Legendre recurrence as in
\eqref{eq:boundary-defect} gives the identity. The lower term at
$N=1$ uses $P_0=1$ and $P_1(1-t)=1-t$. If $bV$ contains only even
powers of $z$, collecting those coefficients gives the symmetric
polynomial $Q(y,t)$. Conversely a symmetric representation yields
$U(z,t)=Q(z^2,t)$, and uniqueness forces $bV=Q(z^2,t)$.

For a domain, embed $R$ into its fraction field. The field
classification gives the necessary conditions. For $W=zF(z^2)$,
the coefficients of $F$ lie in $R$ since they are precisely the
odd coefficients of $W$. Divisibility by a power of $t$ is
coefficientwise, and the formula \eqref{eq:W-formula} uses only
the integral coefficients of $T$. For a mixed weight, when $b\ne0$,
$b\rho=0$ is equivalent to $\rho=0$. If $V\ne0$ and its lowest power
of $t$ among all coefficients in $z$ is $-k<0$, multiplication by a
nonzero $b$ of order $e$ makes that lowest power $e-k$ because the
two leading coefficients have nonzero product. This proves the
assertion on least factors, including $1$ if all powers are nonnegative.

Finally, for the sampling assertion apply the rational injectivity
proof separately to the coordinates of a triangular perturbation
$H$ in the vector space spanned by its coefficients in $R_{\Q}$.
When a sampling condition fails, the two perturbations in the
necessity proof of Theorem~\ref{thm:sampling} have integral
coefficients and a monic coefficient polynomial. They are therefore
nonzero over $R$ and give the required failures of injectivity.
\end{proof}

For an example where $b\rho=0$ with $\rho\ne0$, take
$R=\Z\times\Z$, $G=(1,z)$ and $b=(0,t)$. Since
$\mathcal D_t(1)=tz$, the two coordinates give
$V=(0,t^{-1})$ and $\rho=(1,0)$. Then $bV=(0,1)$ gives the
two endpoint coefficients $A=C=(0,s)$.

\begin{remark}[Rational dependence on the evaluation variable]
For a field $K$ of characteristic zero and $G\in K(t)[z]$, division
by $\mathcal D_t$ over $K(t)$ again produces a unique quotient $V$
and scalar residual $\rho$. Given $b\in K[t]\setminus\{0\}$, the
identity is interpreted in $K(t)$ and the endpoints must still be
polynomial. Let $q\in K[t]$ be a nonzero common denominator of $G$. Multiplying the
identity by $q$ gives polynomial data $qbG,qA,qC$.
Elimination gives $qA(s,t)=s\widetilde U(2s+1,t)$,
$qC(s,t)=s\widetilde U(2s-1,t)$ and
$\mathcal D_t\widetilde U=qbG$. Evaluating the first identity
at $s=0$ gives $A(0,t)=0$. Hence $A=sA_1$ and, by the affine
substitution $s=(z-1)/2$, one has
$\widetilde U=qU$ with $U(z,t)=A_1((z-1)/2,t)\in K[z,t]$.
Cancelling $q$ yields $\mathcal D_t U=bG$. Uniqueness of division
over $K(t)$ gives $\rho=0$ and $U=bV$. Conversely, $\rho=0$ and
polynomiality of $bV$ give the telescoping identity by the increments
in Corollary~\ref{cor:full-mixed-weight}.
Thus, for a nonzero weight with $\rho=0$, the monic least factor
is the least common multiple of the monic reduced denominators
of the nonzero coefficients of $V$. Each denominator must divide $b$
by coprimality with its numerator, and their least common multiple
suffices. For instance $(tz^2+2)/(t+1)$ has $V=z/(t+1)$
and least factor $t+1$.
\end{remark}

\begin{remark}[Positive characteristic]\label{rem:positive-char}
For an odd prime $p$, the Legendre polynomials have a coefficientwise
reduction in $\mathbb F_p[t]$. To see the denominators, put
$\Phi(u)=\sum_{n\ge0}P_n(x)u^n$. Multiplying \eqref{eq:legendre}
by $u^n$ and summing, with the initial values, gives
$(1-2xu+u^2)\Phi'=(x-u)\Phi$. Thus
$((1-2xu+u^2)\Phi^2)'=0$ and its constant term is $1$.
At $x=1-t$ the solution with constant term $1$ is
\[
 \Phi(u)=(1-u)^{-1}
 \sum_{j\ge0}\binom{2j}{j}\left(\frac{-tu}{2(1-u)^2}\right)^j .
\]
Every coefficient belongs to $\Z[1/2,t]$. In characteristic $p$ the
nonzero even weight $z^{p+1}-z^2=z(z^p-z)$ vanishes at every
integer node $z=2n+1$, since $a^p=a$ for $a\in\mathbb F_p$. It therefore has the zero boundary for $b=1$.
In addition, adding $s^p-s$ to either endpoint coefficient preserves
every integer truncation. These examples disprove both the oddness
criterion and polynomial uniqueness in this setting.
\end{remark}

\begin{corollary}[Exceptional odd primes for a fixed sampling set]\label{cor:good-primes}
Fix an integer $D\ge0$ and a finite set $S$ of positive truncation
indices. Take the $q=(D+1)(D+2)/2$ monomials $t^i y^j$ with
$0\le j\le i\le D$. Retain the notation $u_n=(2n+1)^2$ and
$p_n(t)=P_n(1-t)$. Form an integer matrix whose column $(i,j)$,
in the block of rows indexed by $N\in S$, is the coefficient vector
in ascending powers $t^0,\ldots,t^{N+D}$ of
\[
 2^N N t^i\big(u_N^jp_{N-1}(t)-u_{N-1}^jp_N(t)\big).
\]
Let $\delta$ be the nonnegative greatest common divisor of its
$q$-rowed square minors, taken to be $0$ if there are no such
minors or they all vanish. For every odd prime $p$ the sampled
boundary map is injective on the triangular space over $\mathbb F_p$
if and only if $p\nmid\delta$. In particular $\delta\ne0$ exactly
for the sampling sets of Theorem~\ref{thm:sampling}.
\end{corollary}
\begin{proof}
The series in Remark~\ref{rem:positive-char} gives, by first expanding
$(1-u)^{-(2j+1)}$ and then extracting $[u^n]$,
\[
 p_n(t)=\sum_{j=0}^n(-t/2)^j\binom{2j}{j}\binom{n+j}{2j}.
\]
Hence $2^np_n(t)$ has integral coefficients. The displayed matrix
maps the coefficient vector of $H$ to the concatenated coefficient
vectors of $2^N B_N(H)$ for $N\in S$. It includes the factor $N$,
which can vanish upon reduction. Multiplication by $2^N$ is invertible
in odd characteristic. Over any field the columns are independent
exactly when some $q$-rowed square minor is nonzero, by Gaussian
elimination. Over $\Q$ this is equivalent to $\delta\ne0$.
Over $\mathbb F_p$ all these minors vanish exactly when their integer
greatest common divisor is divisible by $p$, including $\delta=0$.
\end{proof}

For instance $D=1$, $S=\{2\}$ and the ordered basis $(1,t,ty)$
give the following block after the identically zero constant row
is removed:
\[
 \begin{pmatrix}16&0&128\\-12&16&16\\0&-12&-108\end{pmatrix}.
\]
Indeed $p_1=1-t$, $p_2=1-3t+3t^2/2$, $u_1=9$ and $u_2=25$.
The determinant is $16(-1728+192)+128\cdot144=-6144=-3\cdot2^{11}$.
Thus $3$ is the only exceptional odd prime. Modulo $3$ the nonzero
perturbation $1+t(y-1)$ vanishes under the sampled map, as its
coefficient vector $(1,-1,1)$ is in the kernel of the displayed block.

\begin{theorem}[All truncations in odd characteristic]\label{thm:one-block}
Let $p$ be an odd prime and $R$ a nonzero commutative $\mathbb F_p$-algebra
with identity. Use the coefficientwise reductions of $P_n$, put $x=1-t$,
and let $G\in R[z,t]$, $b\in R[t]$. For $j\ge0$ put
\[
 S_j(t)=\sum_{n=0}^{j-1}G(2n+1,t)P_n(x),\qquad S_0=0 .
\]
There exist $A,C\in R[s,t]$ with
$bS_N=A(N,t)P_{N-1}(x)-C(N,t)P_N(x)$ for every $N\ge1$
if and only if $bS_p=0$ in $R[t]$.

For $b=1$ and an index-only weight $G=W(z)$, the criterion is exactly
$W(-a)=-W(a)$ for every $a\in\mathbb F_p$. This is equivalent to
the remainder of $W$ modulo $z^p-z$ being odd. For mixed weights as well, if some non-zero-divisor $b$
works in $R[t]$, then $1$ works. In particular, over a domain any
nonzero admissible factor can be replaced by $1$.
\end{theorem}
\begin{proof}
Write $D=1-2xu+u^2$, $h=(p-1)/2$ and
$\Phi(x,u)=\sum_{j\ge0}P_j(x)u^j$. Before reduction, $D\Phi^2=1$
by Remark~\ref{rem:positive-char}. Raising this identity to the
power $h$ and multiplying by $\Phi$ gives $\Phi=D^h\Phi^p$.
After reduction, $\Phi(x,u)^p=\Phi(x^p,u^p)$ because the coefficients
of the $P_j$ lie in the prime field. The constant coefficient in
$u$ of $\Phi(x^p,u^p)$ equals one and its next possible term has
degree $p$. Comparing coefficients through degree $p-1$ therefore gives
$D^h=\sum_{j=0}^{p-1}P_j(x)u^j$. This polynomial is reciprocal in $u$.
Taking first the coefficient of $u^{kp+j}$ and then using reciprocity
gives the Schur and Holt congruences, respectively
\cite[Eqs.~(8), (10)]{Noe}:
\[
 P_{kp+j}(x)=P_k(x^p)P_j(x),\qquad
 P_{p-1-j}(x)=P_j(x)\qquad(0\le j<p).
\]
In particular $P_{p-1}=1$. For $N=kp+r$ with $0\le r<p$, the
arguments of $G$ repeat in each block. Summing $k$ complete blocks
and then the last $r$ terms yields
\[
 S_{kp+r}=S_p\sum_{i=0}^{k-1}P_i(x^p)+P_k(x^p)S_r .
\]
At $N=p+1$, both boundary coefficients take their values at $N=1$.
The two endpoint polynomials are $P_1(x^p)P_0(x)$ and
$P_1(x^p)P_1(x)$. Subtract $P_1(x^p)$ times the identity at $N=1$
from the identity at $N=p+1$. The block formula leaves $bS_p=0$.

Conversely, suppose $bS_p=0$. At $N=kp+r$, $1\le r<p$, the identity
follows by multiplication by $P_k(x^p)$ from the identity at $N=r$.
We construct all solutions of that finite system. In $\mathbb F_p[t]$
the pair $P_{r-1}(x),P_r(x)$ is coprime: a common divisor at $r\ge2$
divides $(r-1)P_{r-2}(x)$ by the recurrence, and $r-1$ is invertible.
Iteration reaches $P_0=1$. Choose $U_r,V_r\in\mathbb F_p[t]$ with
$U_rP_{r-1}-V_rP_r=1$. Evaluation is at $x=1-t$ throughout.
The two residues of every solution at $s=r$ are precisely
\[
 A_r=bS_r U_r+J_r P_r,\qquad
 C_r=bS_r V_r+J_r P_{r-1},\qquad J_r\in R[t].
\]
Indeed these pairs give $bS_r$ by multiplication and subtraction. For
a difference $(a,c)$ of two solutions, $aP_{r-1}=cP_r$ implies
$a=(U_r c-V_r a)P_r$ and $c=(U_r c-V_r a)P_{r-1}$.

At $r=0$ take $A_0=C_0=0$; this is forced. The identities at $N=p,2p$
read $A_0-C_0 X=0$ and $A_0X-C_0P_2(X)=0$, where $X=x^p$.
Thus $C_0(X^2-P_2(X))=C_0(1-X^2)/2=0$. This last factor has unit
leading coefficient as a polynomial in $t$ and is a non-zero-divisor.
This proves $C_0=A_0=0$. Finally $1-(s-r)^{p-1}$ takes value one
at $r$ and zero at every other residue. Interpolating the pairs
$(A_r,C_r)$ with these polynomials gives $A,C$ for every $N$. All
other lifts differ by multiples of $s^p-s$ in the two coordinates:
successive monic divisions by $s-r$ apply since any two residues
differ by a unit.

For $G=W(z)$ and $b=1$, pair $j$ with $p-1-j$ in $S_p$ to obtain
\[
 S_p=W(0)P_h(x)+
 \sum_{j=0}^{h-1}\bigl(W(2j+1)+W(-(2j+1))\bigr)P_j(x).
\]
For $0\le j\le h$ the leading coefficient
$2^{-j}\binom{2j}{j}$ of $P_j(x)$ is a unit as $2j<p$.
Thus the displayed polynomials are independent over $R$, by
descending degree. Their coefficients vanish precisely when the node
function is odd, since $2$ is invertible and the listed pairs exhaust
the nonzero nodes. The remainder of degree $<p$ of $W$ is uniquely
determined by these $p$ values, by the same interpolation argument.
It is therefore odd exactly when its values are odd. Finally, if multiplication by $b$ on $R[t]$ is injective, $bS_p=0$
forces $S_p=0$. Applying the criterion with $b=1$ proves the last assertion.
\end{proof}

For arbitrary $R$, some nonzero polynomial factor works exactly when
some nonzero constant of $R$ annihilates all coefficients of $S_p$.
Indeed the admissible factors form the annihilator of $S_p$ in $R[t]$.
If $S_p=0$, use $1$. Otherwise, following the polynomial zero-divisor
argument of McCoy~\cite{McCoy}, take a nonzero annihilator $g$ of least
degree and write $S_p=\sum_i d_i t^i$. Descend from its highest
coefficient. If $d_jg=0$ for $j>i$, then
$g\sum_{j\le i}d_jt^j=0$, so $d_i$ times the leading coefficient of
$g$ is zero. Thus $d_i g$ is zero or has strictly smaller degree; it
still annihilates $S_p$. Minimality forces $d_i g=0$. By induction the
nonzero leading coefficient of $g$ annihilates every $d_i$. The converse
follows by multiplication.

For instance, in characteristic $3$, $P_0=1$, $P_1=x$, $P_2=1$ and
$W(z)=z$ gives $S_1=S_2=1$, $S_3=0$. The choices
$A(s,t)=1-(s-1)^2$ and $C(s,t)=(s-2)^2-1$ give the boundary with
factor $1$ at every truncation. At $p=2$ the present normalization
has $P_2(1-t)=1-3t+3t^2/2$, which has no coefficientwise reduction.

\subsection{An integral change of variable at two}
The obstruction at $2$ concerns the choice of variable. To keep
integral coefficients, replace $t$ by $2u$ before reducing.
This changes the problem at two since $2$ is no longer invertible.
The first two binary digits admit a uniform formula even for mixed
weights.

\begin{theorem}[A one-endpoint formula modulo four]\label{thm:four}
Let $R$ be a commutative algebra with identity over $\mathbb Z/4\mathbb Z$.
Write $\widehat P_n(u)=P_n(1-2u)$, using its integral expansion, and take
$G\in R[z,u]$. Put $g=G(1,u)$ and $g_1=(\partial G/\partial z)(1,u)$.
Then, for all positive integers $N$,
\[
 \sum_{n=0}^{N-1}G(2n+1,u)\widehat P_n(u)
 =\big[N g+N(N-1)(g_1+ug)\big]\widehat P_{N-1}(u)\quad\text{in }R[u].
\]
In particular the factor $1$ works for every polynomial weight in
this normalization. After reduction modulo two the sum becomes $Ng$.
\end{theorem}
\begin{proof}
The expansion used in Corollary~\ref{cor:good-primes} gives
\[
 \widehat P_n(u)=\sum_{j=0}^n(-u)^j\binom{2j}j\binom{n+j}{2j}.
\]
For $j>0$ the central binomial coefficient equals
$2\binom{2j-1}{j-1}$, so $\widehat P_n\equiv1\pmod2$.
In $\widehat P_{2i+1}-\widehat P_{2i}$ the coefficient of $(-u)^j$ for $j\ge1$ is
$\binom{2j}j\binom{2i+j}{2j-1}$ by Pascal's identity. For even $j$
the second factor is even, since $(1+X)^{2i+j}$ reduces to a polynomial
in $X^2$ modulo two. For odd $j>1$, write $j=2s+1$, $s\ge1$.
Modulo two, $\binom{2j-1}{j-1}$ equals the coefficient of $X^{2s}$
in $(1+X)(1+X^2)^{2s}$, namely $\binom{2s}s\equiv0$.
Both cases give divisibility by four of the product.
At $j=1$ the coefficient is $2(2i+1)$, so
\[
 \widehat P_{2i+1}-\widehat P_{2i}=2u,\qquad \widehat P_{2i+1}+\widehat P_{2i}=2+2u\quad\text{in }R[u].
\]
Taylor expansion here is the binomial theorem with
$(2n)^2=0$. Thus $G(2n+1,u)=g+2ng_1$.
Each pair contributes $2g+2ug+2g_1$. For $N=2l$ the sum therefore
equals $2l(g+ug+g_1)$. For $N=2l+1$ it has the extra term
$g\widehat P_{2l}$. Since $N(N-1)\equiv2l\pmod4$ in both cases, and
$2\widehat P_{N-1}=2$, the two expressions are precisely the stated formula.
\end{proof}
For $G=z$ and $N=2$, the left side is $1+3(1-2u)=2u$ modulo
four. The right side is $(2+2(1+u))(1-2u)=2u$ there as well.
This assertion uses the rescaled variable throughout and does not
imply coefficientwise reduction of the original $P_n(1-t)$ at two.

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{legendre\_sums/} of that
archive, and the paths below are relative to it.

Run \texttt{python check\_dyadic.py} for $1\,300$ coefficientwise
checks of Theorem~\ref{thm:four} with index monomials of degrees
zero through twelve and truncations one through one hundred.

The script \texttt{verify\_odd\_blocks.py} tests the one-block criterion against direct coefficientwise Legendre sums and constructs the unrestricted endpoints at successive positive truncations.

The SymPy script \texttt{verify\_free\_endpoints.py} checks the obstruction for even weights through
degree sixteen and evaluates ninety-six unrestricted boundary identities
for weights involving both variables. It also verifies the examples over a product
ring and with a rational weight, the twenty-five expansions through
$P_{24}$, and the determinant in Corollary~\ref{cor:good-primes}.
The script \texttt{verify\_legendre.py} compares the polynomial
identities by exact arithmetic for degrees zero through twelve and
truncations one through twenty-five. It also checks the two short
chains in degrees three and four. The script \texttt{verify\_sampling.py} checks injectivity for every
subset of $\{1,\dots,7\}$ for $D=0,\ldots,4$ by exact rational
row reduction of \eqref{eq:sample-edge}. It also verifies the
formula for weights depending on $t$ on explicit polynomial inputs.
The Legendre and sampling scripts use only the Python standard library.

The script \texttt{independent/check\_boundary\_formulas.py}, written
for the revision of December 2026 without reference to the programs
above, generates the Legendre polynomials by \eqref{eq:legendre} and
compares coefficients. It confirms Lemmas~\ref{lem:triangular}
and~\ref{lem:Newtonbasis} in low degree, $156$ instances of the
boundary formula of Theorem~\ref{thm:all-weights} for random integral
weights of degree at most five, the identity \eqref{eq:ConjA} for
$m\le6$, $600$ instances of Theorem~\ref{thm:four} with random mixed
weights and $N\le60$, and the criterion of Theorem~\ref{thm:one-block}
for $122$ random weights at the primes $3\le p\le13$.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical exploration, preparation
of the text, revision of arguments and computational checks. Claude assisted with
an independent verification pass in December 2026 and with the programs
in \texttt{independent/}. The
supplement records the scope of the calculations. The manuscript
does not claim formal verification of the proofs.

\end{document}